\documentclass[10pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1.08in,top=1.01in,bottom=1.01in,headheight=15pt]{geometry}
\usepackage{amsmath,amsthm,newtxtext,newtxmath,microtype}
\usepackage{booktabs,fancyhdr,needspace,tikz,enumitem}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\definecolor{linkblue}{HTML}{184FAD}
\usepackage[colorlinks,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,
  bookmarksnumbered=true,pdfdisplaydoctitle=true,
  pdftitle={A combinatorial atlas for the Kahn-Saks inequality and its equality cases},
  pdfauthor={Mitchell Gracie},
  pdfkeywords={linear extensions, log-concavity, Kahn-Saks inequality, combinatorial atlas}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\setlist[enumerate]{label=(\arabic*),leftmargin=2.2em,itemsep=2pt,topsep=3pt}
\setlist[itemize]{leftmargin=1.6em,itemsep=2pt,topsep=3pt}
\newcommand{\R}{\mathbb R}
\newcommand{\PP}{\mathbb P}
\newcommand{\up}{{+}}
\newcommand{\dn}{{-}}
\newcommand{\last}{\alpha}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{\vspace{-1.4em}\bfseries A combinatorial atlas for the Kahn--Saks\\ inequality and its equality cases}
\author{Mitchell Gracie\\[2pt]
{\small Independent researcher}\\
{\small\href{mailto:mitch.gracie@gmail.com}{\texttt{mitch.gracie@gmail.com}}}}
\date{}
\begin{document}
\maketitle
\vspace{-2em}
\begin{abstract}
Let $N_k$ be the number of linear extensions of a finite poset in which $y$ is exactly $k$ places
after $x$. Kahn and Saks proved $N_kN_{k+2}\le N_{k+1}^2$ for $k\ge1$ with the Alexandrov--Fenchel
inequality. We give a proof by induction on the poset that uses only linear algebra. It follows the
combinatorial atlas of Chan and Pak, which was known to give Stanley's inequality for the position
of one element. The new point is the step in which $x$ is removed. The matrices before and after this step are
indexed by sets of different kinds. We connect them by a linear map with negative entries, and show that the
induction survives. We then use the same matrices to determine when equality holds, which van Handel, Yan and Zeng did with
the equality cases of the Alexandrov--Fenchel inequality for polytopes. Equality puts an explicit vector in the kernel of the matrix, and so, as long as certain counts are positive, it passes to smaller posets.
We also prove log-concavity for the gap between two sets of elements, in two forms, and need both for the equality cases.
\end{abstract}

\section{Introduction}

\begin{theorem}[Kahn and Saks \cite{KS}]\label{thm:ks}
Let $x,y$ be distinct elements of a finite poset with $y\not<x$, and let $N_k$ be the number of
linear extensions in which $y$ is exactly $k$ places after $x$. Then $N_kN_{k+2}\le N_{k+1}^2$ for
all $k\ge1$.
\end{theorem}

The theorem is a standard tool for the $1/3$--$2/3$ conjecture, as in \cite{KS,ABCH,Gr}.
Adding a least element for $x$ gives Stanley's inequality \cite{St}: the number of linear extensions
with $y$ in place $k$ is log-concave in $k$. Both original proofs apply the Alexandrov--Fenchel
inequality to sections of the order polytope. Shenfeld and van Handel \cite{SvH} found a proof of
that inequality for polytopes in which a one-step Bochner argument passes a statement on quadratic
forms from the facets to the body. Chan and Pak \cite{CP,CPintro} removed the geometry. In their
\emph{combinatorial atlas} the bodies become vertices of an acyclic graph, each with a symmetric matrix,
and the facets become edges. This gave an elementary proof of Stanley's inequality and many
extensions. They also gave an atlas for the Alexandrov--Fenchel inequality itself \cite{CPintro}, from which
Theorem~\ref{thm:ks} follows by way of polytopes. But they noted there that the Kahn--Saks inequality, the closest one to Stanley's, ``does not have
a combinatorial atlas proof'', and we know of no later one. Here the induction is on the poset, and no polytopes
are used.

Peng and Wu \cite[Appendix~A]{PW} recently gave another proof of Theorem~\ref{thm:ks} that does not quote the
Alexandrov--Fenchel inequality. They count grid points in polytopes given by bounds on differences of coordinates, start from a discrete
Brunn--Minkowski inequality, and pass a statement on signatures from the contractions of a graph to the graph.
Their induction and ours have the same general form. In ours the rows of the matrices belong to elements
of the poset, the numbers in them are linear combinations of weighted counts of linear extensions, and there is no passage to volumes.
For posets of width two with $x$ and $y$ in the same chain of a partition into two chains, Chan, Pak and Panova \cite{CPP} have a proof by injections. For Stanley's inequality there are recent proofs by a
coupling \cite{V} and by an injection \cite{Ho}.

\paragraph{Equality.} Van Handel, Yan and Zeng \cite{vHYZ} determined the equality cases in Theorem~\ref{thm:ks}. Let $P$ be the poset and $n=|P|$. We
write $P_{<a}$ and $P_{>a}$ for the sets of elements below and above $a$, and $P_{a<\cdot<b}$ for the set of elements strictly between $a$ and $b$. 
\Needspace{9\baselineskip}
The conditions, taken from \cite[Definition~1.4]{vHYZ}, are
\begin{itemize}[leftmargin=3.2em]
\item[(M$_k$)] $|P_{<u}|+|P_{>y}|>n-k$ for all $u>x$ with $u\ne y$, $u\not>y$;
\item[(M$^*_k$)] $|P_{>u}|+|P_{<x}|>n-k$ for all $u<y$ with $u\ne x$, $u\not<x$;
\item[(E$_k$)] $|P_{u<\cdot<y}\cup\{x\}|>k$ for all $u<x$, and $|P_{<y}\cup\{x\}|>k$;
\item[(E$^*_k$)] $|P_{x<\cdot<u}\cup\{y\}|>k$ for all $u>y$, and $|P_{>x}\cup\{y\}|>k$;
\item[(C$_k$)] $|P_{w<\cdot<y}|+|P_{x<\cdot<u}|>k-2$ for all $w<u$ with $w<y$, $u>x$, $w$ incomparable to $x$ and $u$ incomparable to~$y$.
\end{itemize}

\begin{theorem}[van Handel, Yan and Zeng \cite{vHYZ}]\label{thm:eq}
Let $x\ne y$ be elements of $P$ with $y\not<x$, let $2\le k\le n-2$ and $N_k>0$.
\begin{enumerate}
\item $N_k^2=N_{k-1}N_{k+1}$ if and only if $N_{k+1}=N_k=N_{k-1}$ or $N_{k+1}=2N_k=4N_{k-1}$.
\item $N_{k+1}=N_k=N_{k-1}$ if and only if there is $z\in\{x,y\}$ such that, in every linear extension with $y$ exactly $k$ places after $x$, $z$ is neither first nor last, and the elements directly before and directly after $z$ are incomparable to $z$. This holds for
$z=x$ if and only if \textup{(M$_k$)} and \textup{(E$_k$)} hold, and for $z=y$ if and only if \textup{(M$^*_k$)} and \textup{(E$^*_k$)} hold.
\item $N_{k+1}=2N_k=4N_{k-1}$ if and only if \textup{(E$_k$)}, \textup{(E$^*_k$)} and \textup{(C$_k$)} hold, no element is strictly between $x$ and $y$, and none is incomparable to both.
\end{enumerate}
\end{theorem}

They start from the equality cases of the Alexandrov--Fenchel inequality for convex polytopes, a deep theorem of Shenfeld and van Handel \cite{SvH2}, and
translate them into combinatorics. Part (2) for a given $z$ is slightly more than they state. The flat case had been conjectured, up to minor corrections, by Chan, Pak and Panova \cite[Conjecture~8.7]{CPP}. That the conditions are sufficient is elementary, and we follow the argument of \cite{vHYZ} there. We give a new proof that they are necessary, from the atlas and a second one of the same kind. For Stanley's inequality Chan and
Pak \cite{CP} derived the equality cases from their atlas. There only the flat case occurs.

\paragraph{Gaps between sets.} The next two results concern two sets in place of two elements. Both are used in the proof of Theorem~\ref{thm:eq}.

\begin{theorem}[Gap between two sets]\label{thm:gap}
Let $X,Y$ be subsets of an $n$-element poset with $a<b$ for all $a\in X$ and $b\in Y$. In a uniformly
random linear extension let $G$ be the position of the first member of $Y$ minus the position of the
last member of $X$, where the first is $n+1$ if $Y=\emptyset$ and the second is $0$ if
$X=\emptyset$. Then
\[ \PP(G>i)\,\PP(G>i+2)\le\PP(G>i+1)^2\qquad(i\ge0). \]
\end{theorem}

This is close to known results. The Alexandrov--Fenchel inequality gives it too: for $0\le i\le n$ the number $\PP(G>i)$ is, up to a constant, the mixed volume of $n-i$ copies of the order
polytope and $i$ copies of its face where the coordinates are $0$ on $X$ and $1$ on $Y$ (Remark~\ref{rem:mixed}). Inserting a new element just below $y$ in Theorem~\ref{thm:ks}
gives the case where $Y=\{y\}$ and $X$ is the set of all elements below $y$ \cite[Section~3.2]{ABCH}. Vignali
\cite[proof of Lemma~4.3]{Vi} has the analogue for a random point of the order polytope, and Aguilera \cite[Theorem~1]{Ag2} shows that
$\mathbb E(G-i)_+$ is log-concave when $X$ and $Y$ are the sets of elements that must come before and after a new one.

\begin{theorem}[Crossing gap]\label{thm:cross}
Let $X,Y$ be nonempty subsets of a finite poset $S$. For $j\ge0$ let $F_j$ be the number of linear extensions of $S$ in which the position of the last member of $X$ minus the position of the first member of $Y$ is at most $j$. Then
$F_jF_{j+2}\le F_{j+1}^2$ for all $j\ge0$.
\end{theorem}

No relation between $X$ and $Y$ is assumed. This also follows from the Alexandrov--Fenchel inequality: for $0\le j\le|S|$ the number $F_j$ is $|S|!$ times the mixed volume of $|S|-j$ copies of $\{t\in\mathcal O:t_a\le t_b\text{ for }a\in X,\,b\in Y\}$ and $j$ copies of $\mathcal O$, where
$\mathcal O$ is the order polytope of $S$ (Remark~\ref{rem:mixed}). We prove it with a second atlas (Section~\ref{sec:cross}).

Theorems~\ref{thm:ks} and~\ref{thm:gap} follow from one statement. Let $V$ be a finite poset, $y\in V$, and $L\subseteq V\setminus\{y\}$
with $y\not<\ell$ for all $\ell\in L$. Let $c_d$ be the number of linear extensions of $V$ in which $y$ comes after
all of $L$, with exactly $d$ elements between the last member of $L$ and $y$. If $L=\emptyset$, let $c_d$ count
those with exactly $d$ elements before $y$. We assume
\begin{equation*}\tag{H}\label{H}
 |L|\le1,\quad\text{or no element of $V$ is below }y .
\end{equation*}

\begin{theorem}\label{thm:main}
Under \eqref{H}, $c_dc_{d+2}\le c_{d+1}^2$ for all $d\ge0$.
\end{theorem}

Theorem~\ref{thm:ks} is the case $L=\{x\}$, with $c_d=N_{d+1}$. Theorem~\ref{thm:gap} takes $L=X$ and
adds a new element $y$ just below $Y$ (Section~\ref{sec:end}). Without \eqref{H} the theorem is false
(Example~\ref{ex:H}).

\paragraph{The idea.}
Build linear extensions by removing first and last elements. A set $Q\ni y$ of remaining elements is
\emph{bound} if it still contains a member of $L$, and \emph{free} if not. In a free state we only have to
place one element, $y$. There we use a matrix like that of Chan and Pak, with rows indexed by the
elements that can be removed first and by those that can be removed last. These have two weights, which
say whether a removed element is counted before $y$ or after it.

In a bound state, elements removed at the bottom come before the last member of $L$. They are not
counted, so they all have the same weight, and there is no use for removals at the top. The matrix
has a row for each minimal element other than $y$ and one extra row $\last$, which accounts for the elements that
will be counted later. When the last member $u$ of $L$ is removed, the state becomes free and the
vectors must change type. We need a linear map $T_u$ from the bound space to the free space. Two requirements leave no choice (Remark~\ref{rem:forced}): it respects the two constant vectors, and it
takes the basis vector of a minimal element other than $u$ to that of the same element. By linearity it then takes the
basis vector of $u$ to
\begin{equation}\label{eq:idea}
 -\sum_{t\ne u\text{ minimal in }Q}w_{(\up,t)}\;+\sum_{v\text{ maximal in }Q-u}w_{(\dn,v)} ,
\end{equation}
where $t$ and $v$ are different from $y$.
So removals at the bottom are exchanged for removals at the top. The map has negative entries, while the maps for Stanley's inequality in \cite{CP} only copy coordinates. Maps with negative entries also occur in the atlas for the Alexandrov--Fenchel inequality \cite[Section~6]{CPintro}. The atlas needs a certain defect matrix to have nonpositive
entries off the diagonal. With \eqref{eq:idea} the negative terms cancel exactly, and this
remains true (Case~3 of Lemma~\ref{lem:off-bound}).

There is a second difficulty. In a bound state the argument is available only for one of the two weights, so we
cannot perturb all weights to make the matrices irreducible. We add a long chain above the poset. This changes no
count, and it leaves room for both the weights that the induction uses up and those that provide positivity (Section~\ref{sec:bound}).

For the equality cases let $\theta=N_k/N_{k-1}$. If equality holds, then $A-\theta B$ is in the kernel of the matrix, where $A$ and $B$ are the two constant vectors (defined below, like the transition maps). The transition maps fix $A$ and $B$. So
equality passes to smaller posets with the same ratio $\theta$, as long as certain counts are positive (Section~\ref{sec:inherit}). If we get past the removal of $x$, or in the dual poset past that of $y$, we end with a poset of three elements, and $\theta=1$. The
only obstruction is that at least $k$ elements other than $x$ are below $y$ when $x$ has become minimal, and dually that at least $k$ elements other than $y$ are above $x$ when $y$ has become maximal. In this case we remove everything below $x$ and above $y$. The numbers in question
for the poset that is left are double sums over the distance between two sets, and Theorems~\ref{thm:gap} and~\ref{thm:cross} force $\theta=2$ (Section~\ref{sec:eq}).

\paragraph{Formal verification.} Theorems~\ref{thm:ks}--\ref{thm:main} have been proved in full in Lean~4 with mathlib, along the lines of this paper, with no axioms beyond the three standard ones of Lean.
Some steps differ. For example, the numbers of both atlases are defined there by their recurrences and then shown to count linear extensions. Lemma~\ref{lem:bochner} is proved there with eigenvectors, and condition (C$_k$) is obtained by deleting relations and applying the sufficiency of the conditions, and not from the words used in Section~\ref{sec:eq}. The examples and Remark~\ref{rem:mixed} are not formalized. The Lean proof of the theorem in \cite{Gr} uses Theorem~\ref{thm:gap}, by way of Theorem~\ref{thm:main}. The code is available at \url{https://github.com/mitchellgracie/linear-extensions-lean}. There are other Lean proofs of the Kahn--Saks inequality, by Peng and Wu
\cite{PW} with the method above and by Aguilera \cite[Appendix~A]{Ag} from the Alexandrov--Fenchel inequality.

\section{States and counts}

Fix $V,y,L$ as in Theorem~\ref{thm:main}. A \emph{state} is a set $Q\subseteq V$ with $y\in Q$, with
the induced order. It is \emph{free} if $L\cap Q=\emptyset$ and \emph{bound} otherwise. We write $Q-u$ for
$Q\setminus\{u\}$. Let $m(Q)$ and $M(Q)$ be the sets of minimal and of maximal elements of $Q$, in both
cases \emph{without} $y$. For $u\in m(Q)$ let $\nu_Q(u)$ be the set of $t\in Q-y$ for which
$u$ is the only element of $Q$ below $t$. For $r\ne s$ in $m(Q)$ let $\nu_Q(r,s)$ be the set of $t\in Q-y$ for which $r$
and $s$ are the only elements of $Q$ below $t$. Define $\nu^-_Q(v)$ and $\nu^-_Q(r,s)$ dually, with
maximal elements and elements above.

\begin{lemma}\label{lem:book}
The following unions are disjoint, and the dual statements hold.
\begin{enumerate}
\item If $u\in m(Q)$, then $m(Q-u)=(m(Q)\setminus\{u\})\sqcup\nu_Q(u)$ and $M(Q-u)=M(Q)\setminus\{u\}$.
\item If $r\ne s$ in $m(Q)$, then $\nu_{Q-r}(s)=\nu_Q(s)\sqcup\nu_Q(r,s)$ and
$m(Q-r-s)=(m(Q)\setminus\{r,s\})\sqcup\nu_Q(r)\sqcup\nu_Q(s)\sqcup\nu_Q(r,s)$.
\item If $u\in m(Q)$, $v\in M(Q)$ and $u\ne v$, then $m(Q-u-v)=(m(Q)\setminus\{u,v\})\sqcup(\nu_Q(u)\setminus\{v\})$.
\end{enumerate}
\end{lemma}
\begin{proof}
An element $t$ of $Q\setminus\{u,y\}$ is minimal in $Q-u$ exactly when no element of $Q$ other than $u$ is below it.
An element that is maximal in $Q-u$ but not in $Q$ would be below $u$, but $u$ is minimal. This is (1), and (2)
is the same with $\{r,s\}$ for $\{u\}$. For (3) apply the dual of (1) to $v\in M(Q-u)$.
\end{proof}

Let $e(X)$ be the number of linear extensions of $X$, with $e(\emptyset)=1$. For a state $Q$ let
$c_d(Q)$ be the number $c_d$ defined before Theorem~\ref{thm:main} for the poset $Q$ and the set $L\cap Q$.
Splitting by the first element gives
\begin{align}
 Q\text{ free:}&\quad c_{d+1}(Q)=\sum_{u\in m(Q)}c_d(Q-u),\qquad
 c_0(Q)=\begin{cases}e(Q-y)&\text{if $y$ is minimal in }Q,\\0&\text{otherwise,}\end{cases}\label{eq:recf}\\
 Q\text{ bound:}&\quad c_d(Q)=\sum_{u\in m(Q)}c_d(Q-u).\label{eq:recb}
\end{align}
For \eqref{eq:recb} note that $y$ is not first. If $u$ is the only member of $L$ in $Q$, then
the elements between $u$ and $y$ are those of $Q-u$ before $y$, and $Q-u$ is free. Otherwise $u$ is not the last member of $L\cap Q$.

\begin{lemma}\label{lem:counts}
Let $Q$ be a state.
\begin{enumerate}
\item Some $c_d(Q)$ is positive. Let $T\subseteq V\setminus(L\cup\{y\})$ be a set, possibly empty, whose members are above
all elements of $V\setminus T$. Then $c_d(Q)=0$ for $d\ge|Q\setminus T|$. If $Q$ is bound then $m(Q)\neq\emptyset$.
\item If $Q$ is free and $0\le d\le|Q|-2$, then $c_d(Q)=\sum_{v\in M(Q)}c_d(Q-v)$.
\item If $Q$ is free and $y$ is minimal in $Q$, then $c_{d+1}(Q)\le c_d(Q)$ for all $d\ge0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Since $y\not<\ell$ for $\ell\in L$, some linear extension has all of $L\cap Q$ before $y$. The $d$ elements counted are
before $y$, hence not in $T$, and they do not include $y$. If $Q$ is bound, a minimal element below or equal to a member of $L\cap Q$ is not $y$.

(2) Split by the last element of the linear extension. It is not $y$, since $y$ has only $d\le|Q|-2$ elements
before it. Removing it does not change the number of elements before $y$.

(3) Take a linear extension with $d+1$ elements before $y$ and exchange $y$ with the element just
before it. This is allowed because $y$ is minimal, and it is injective.
\end{proof}

\paragraph{Parameters.} A \emph{parameter} is a pair $K=(a,b)$ of nonnegative reals. It is positive
if $a,b>0$. Put
\[ A=(1,0),\qquad B=(0,1). \]
For a list $R=K_1\cdots K_m$ of parameters, $K_i=(a_i,b_i)$, let $E_d(R)$ be the coefficient of $X^d$ in
$\prod_i(a_iX+b_i)$. It does not depend on the order of the list. We write $KR$ for the list $R$ with $K$ added, and define
\[ Z(Q;R)=\sum_{d=0}^{|R|}c_d(Q)\,E_d(R). \]
This is linear in each parameter, symmetric, and nonnegative. It plays the part of a mixed volume of bodies
$a_iA+b_iB$. The numbers we want are the extreme cases
\begin{equation}\label{eq:pure}
 Z(Q;A^jB^k)=c_j(Q).
\end{equation}

\begin{lemma}\label{lem:peel}
Let $K=(a,b)$.
\begin{enumerate}
\item If $Q$ is free and $|R|=|Q|-2$, then
$\displaystyle Z(Q;KR)=a\sum_{u\in m(Q)}Z(Q-u;R)+b\sum_{v\in M(Q)}Z(Q-v;R).$
\item If $Q$ is bound, then $\displaystyle Z(Q;BR)=\sum_{u\in m(Q)}Z(Q-u;R)$.
\end{enumerate}
\end{lemma}
\begin{proof}
We have $E_d(KR)=aE_{d-1}(R)+bE_d(R)$, so $Z(Q;KR)=a\sum_dc_{d+1}(Q)E_d(R)+b\sum_dc_d(Q)E_d(R)$ with
$0\le d\le|R|$. Use \eqref{eq:recf} for the first sum and
Lemma~\ref{lem:counts}(2) for the second. For bound $Q$ use \eqref{eq:recb}.
\end{proof}

So in a free state $a$ is the weight of removing the first element and $b$ that of removing the last. In a bound
state $b$ goes with the removals at the bottom, and there is no recursion for $Z(Q;AR)$.

\section{The atlas}

\begin{definition}[Vectors]
For free $Q$ let $I(Q)$ consist of a \emph{slot} $(\up,u)$ for each $u\in m(Q)$ and a slot
$(\dn,v)$ for each $v\in M(Q)$. An element can have two slots. For bound $Q$ let $I(Q)$ consist of a slot $u$ for each $u\in m(Q)$ and one further
index $\last$. Let $W_Q=\R^{I(Q)}$, with basis vectors $w_s$. A parameter $K=(a,b)$ defines a
\emph{constant vector} in $W_Q$, again written $K$:
\[ \begin{array}{ll}
 Q\text{ free:}& a\text{ at the slots }(\up,u),\quad b\text{ at the slots }(\dn,v);\\
 Q\text{ bound:}& b\text{ at the slots }u,\quad a\text{ at }\last .
\end{array}\]
For a slot $s$ with element $u$ we write $Q-s$ for $Q-u$.
\end{definition}

\begin{definition}[Transition maps]\label{def:T}
For each slot $s$ of $Q$ we define a linear map $T_s\colon W_Q\to W_{Q-s}$.
\begin{itemize}
\item \emph{Free to free.} For $s=(\up,u)$, the vector $T_sg$ agrees with $g$ at all slots of $Q-u$ that are also slots of
$Q$, and at the new slots $(\up,t)$, $t\in\nu_Q(u)$, it has the value $g(\up,u)$. For $s=(\dn,v)$
dually.
\item \emph{Bound to bound.} $T_ug$ agrees with $g$ at $\last$ and at the common slots, and at the new
slots $t\in\nu_Q(u)$ it has the value $g(u)$.
\item \emph{Bound to free}, that is, $L\cap Q=\{u\}$. Put
\[ (T_ug)(\up,t)=\begin{cases}g(\last)+g(t)-g(u)&t\in m(Q)\setminus\{u\},\\ g(\last)&t\in\nu_Q(u),\end{cases}
\qquad (T_ug)(\dn,v)=g(u)\quad(v\in M(Q-u)).\]
\end{itemize}
\end{definition}

In all cases $T_sK=K$ for every parameter $K$. In the last case the values are $a+b-b=a$, then $a$, and $b$.

\begin{remark}\label{rem:forced}
The last map is forced by two requirements: $T_uA=A$ and $T_uB=B$, and $T_uw_t=w_{(\up,t)}$ for
$t\in m(Q)\setminus\{u\}$. The second one gives the entries $Z(Q-u-t;R)$ below, which are symmetric in $u$ and $t$. In $W_Q$ we have
$A=w_\last$ and $B=\sum_{t\in m(Q)}w_t$. Hence $T_uw_\last=A$ and
$T_uw_u=B-\sum_{t\ne u}w_{(\up,t)}$, which is \eqref{eq:idea}.
\end{remark}

\begin{definition}[Forms]\label{def:form}
For $|R|=|Q|-2$ and $h\in W_Q$ let
\[ \lambda_Q(h;R)=\sum_{s}h(s)\,Z(Q-s;R)\;\bigl[{}+h(\last)\,Z(Q;AR)\bigr],\]
and for $|R|=|Q|-3$ and $g,h\in W_Q$ let
\[ \Phi_Q(g,h;R)=\sum_{s}g(s)\,\lambda_{Q-s}(T_sh;R)\;\bigl[{}+g(\last)\,\lambda_Q(h;AR)\bigr].\]
The sums are over the slots, and the terms in brackets occur only if $Q$ is bound.
\end{definition}

\begin{lemma}\label{lem:const}
For parameters $K,K'$, slots $s$, and $h\in W_Q$, with lists $R$ of the lengths required,
\begin{align}
 \lambda_Q(K;R)&=Z(Q;KR),\label{e0}\\
 \Phi_Q(w_s,h;R)&=\lambda_{Q-s}(T_sh;R),\label{e1}\\
 \Phi_Q(h,K;R)&=\lambda_Q(h;KR),\label{e2}\\
 \Phi_Q(K',K;R)&=Z(Q;K'KR).\label{e3}
\end{align}
\end{lemma}
\begin{proof}
\eqref{e0} is Lemma~\ref{lem:peel}. For bound $Q$ the two parts are $b\,Z(Q;BR)$ and $a\,Z(Q;AR)$.
\eqref{e1} is the definition. Since $T_sK=K$, \eqref{e0} gives
$\lambda_{Q-s}(T_sK;R)=Z(Q-s;KR)$ and $\lambda_Q(K;AR)=Z(Q;AKR)$, which proves \eqref{e2}. Then
\eqref{e3} follows from \eqref{e2} and \eqref{e0}.
\end{proof}

\begin{lemma}[Entries]\label{lem:entries}
$\Phi_Q(\cdot,\cdot;R)$ is symmetric. If $s,t$ are slots of different elements,
$\Phi_Q(w_s,w_t;R)=Z(Q-s-t;R)$. If $s,t$ are the two slots of one element, it is $0$. If $Q$ is
free, $\Phi_Q(w_{(\up,u)},w_{(\up,u)};R)=\sum_{t\in\nu_Q(u)}Z(Q-u-t;R)$, and dually for $(\dn,v)$.
\end{lemma}
The diagonal entries of a bound state will not be needed. They can be negative. For example, let $L=\{x\}$ and $Q=\{x,t,y\}$ with the only relation $t<y$. Then $T_xw_x=-w_{(\up,t)}$, and
for the empty list $\Phi_Q(w_x,w_x;\emptyset)=-Z(\{y\};\emptyset)=-1$.
\begin{proof}
If $s,t$ are slots of different elements, then $T_sw_t$ is the basis vector of the slot of $t$ in $Q-s$. This
includes the change from bound to free, where $t$ becomes $(\up,t)$. So \eqref{e1} gives $Z(Q-s-t;R)$. If $s=(\up,u)$ and
$t=(\dn,u)$, then $T_sw_t=0$ and $T_tw_s=0$, because $u$ is not in $Q-u$ and new slots copy the value at the
slot removed. For $s=(\up,u)$ we have $T_sw_s=\sum_{t\in\nu_Q(u)}w_{(\up,t)}$. It remains to compare the
entries of a slot $u$ and $\last$ in a bound state. As $w_\last=A$, \eqref{e1} and \eqref{e0} give
$\Phi_Q(w_u,w_\last;R)=\lambda_{Q-u}(A;R)=Z(Q-u;AR)$, and
$\Phi_Q(w_\last,w_u;R)=\lambda_Q(w_u;AR)=Z(Q-u;AR)$.
\end{proof}

\begin{example}\label{ex:matrix}
Let $V=\{x,u,v,y\}$ be an antichain and $L=\{x\}$. Then $(c_0,c_1,c_2)=(6,4,2)$. The state $V$ is
bound, the list $R$ has one entry $(a,b)$, and in the order $x,u,v,\last$ the matrix is
\[ \Phi_V(\cdot,\cdot;(a,b))=\begin{pmatrix}
 0&a+b&a+b&2a+2b\\ a+b&0&b&b\\ a+b&b&0&b\\ 2a+2b&b&b&2b\end{pmatrix},
\qquad B=(1,1,1,0),\quad A=(0,0,0,1).\]
Removing $x$ makes the state free, and
$T_xw_x=-w_{(\up,u)}-w_{(\up,v)}+w_{(\dn,u)}+w_{(\dn,v)}$. For $(a,b)=B$ the values
$\Phi(A,A)=2$, $\Phi(A,B)=4$, $\Phi(B,B)=6$ are $c_2,c_1,c_0$. The
characteristic polynomial is $\lambda(\lambda+1)(\lambda^2-3\lambda-6)$, with the roots $0$, $-1$ and $(3\pm\sqrt{33})/2$. There is just one positive eigenvalue, which is the reason
for $2\cdot6\le4^2$.
\end{example}

The plan is to show that $\Phi_Q$ has at most one positive direction, by induction, for all $R$ if $Q$ is
free and for suitable $R$ if $Q$ is bound. Then
$\Phi(A,B)^2\ge\Phi(A,A)\Phi(B,B)$, and by \eqref{e3} and \eqref{eq:pure} this is log-concavity.

\begin{remark}[Comparison with \cite{CP}]\label{rem:atlas}
In the language of \cite[Section~5]{CP} the vertices are pairs $(Q,R)$ with $|R|=|Q|-3$, and $\Phi_Q(\cdot,\cdot;R)$ is the matrix at a vertex. For
each application of the induction we take the pairs reached from its starting pair. At a vertex that is not a sink write $R=K_1R_1$, with $K_1=B$ whenever $Q$ is bound. The distinguished vector is $K_1$, and
the edges are indexed by the slots $s$ and lead to $(Q-s,R_1)$. Two slots of one element have the same target. The index $\last$ has no edge.
Equations \eqref{e1}
and \eqref{e2} give the \emph{inheritance} property
$\Phi_Q(w_s,g;K_1R_1)=\Phi_{Q-s}(T_sg,K_1;R_1)$. Proposition~\ref{prop:pull} below is the
\emph{pullback} property. At a bound vertex the distinguished vector $B$ vanishes at
$\last$, so the row of $\last$ does not enter the pullback inequality. In \cite[Definition~5.1]{CP} every vertex that is not a sink has an edge for every index, and all matrices have the same size and nonnegative entries.
The local--global principle \cite[Theorem~5.2]{CP} also assumes that the matrix is irreducible on its support and that the distinguished vector is positive there.
The variant in \cite[Definition~3.1]{CPintro} allows other negative entries, but not on the diagonal.
At a bound vertex the diagonal entries of slots can be negative, and $B$ vanishes at $\last$, whose row is in general not zero. So such a vertex is not covered by their principles as stated, and we use Lemma~\ref{lem:bochner}
instead. It assumes $\Phi(w_s,w_t)\ge0$ only for different slots $s,t$, and treats $\last$ separately.
\end{remark}

\section{The pullback inequality}

Let $|Q|\ge4$, $|R|=|Q|-4$, and let $K=(a,b)$ be a parameter. \emph{If $Q$ is bound we allow only} $K=B$.
Let $k_s=a$ for $s=(\up,u)$, $k_s=b$ for $s=(\dn,v)$, and $k_u=1$ for the slots of a bound state. So
$\sum_sk_sw_s=K$ in $W_Q$. The \emph{defect} is the symmetric form
\[ \Delta(g,h)=\sum_{s}k_s\,\Phi_{Q-s}(T_sg,T_sh;R)-\Phi_Q(g,h;KR),\]
where $s$ runs over the slots.

\begin{lemma}\label{lem:kernel}
$\Delta(h,K')=0$ for all $h\in W_Q$ and all parameters $K'$.
\end{lemma}
\begin{proof}
By \eqref{e2}, \eqref{e1} and the symmetry of $\Phi_Q$,
$\Phi_{Q-s}(T_sh,K';R)=\lambda_{Q-s}(T_sh;K'R)=\Phi_Q(w_s,h;K'R)$. Multiplying by $k_s$ and summing gives
$\Phi_Q(K,h;K'R)=\lambda_Q(h;KK'R)=\Phi_Q(h,K';KR)$.
\end{proof}

\begin{lemma}\label{lem:off-free}
Let $Q$ be free. For $r\ne s$ in $m(Q)$,
\[ \Delta(w_{(\up,r)},w_{(\up,s)})=-a\sum_{t\in\nu_Q(r,s)}Z(Q-r-s-t;R)\le0,\]
and dually for two slots $(\dn,r),(\dn,s)$, with $b$ and $\nu^-_Q$. Between slots $(\up,r)$ and $(\dn,v)$ the
entry of $\Delta$ is $0$.
\end{lemma}
\begin{proof}
\emph{Same side.} Put $P=Q-r-s$. A slot of an element $t\notin\{r,s\}$ contributes
$k\,Z(P-t;R)$, where $k$ is $a$ or $b$. The slot $(\up,r)$ contributes
$a\sum_{t\in\nu_Q(r)}Z(P-t;R)$, because $T_{(\up,r)}$ takes the two vectors to $\sum_{t\in\nu_Q(r)}w_{(\up,t)}$ and
$w_{(\up,s)}$. The slot $(\up,s)$ is similar. The slots $(\dn,r)$ and $(\dn,s)$, if they exist, contribute $0$. We subtract
\[ Z(P;KR)=a\sum_{t\in m(P)}Z(P-t;R)+b\sum_{t\in M(P)}Z(P-t;R).\]
Since $M(P)=M(Q)\setminus\{r,s\}$, the terms with $b$ cancel. By Lemma~\ref{lem:book}(2) the terms with $a$ cancel except for
$t\in\nu_Q(r,s)$. The computation on the other side is the same.

\emph{Opposite sides, $r\neq v$.} Put $P=Q-r-v$. Slots of other elements contribute $k\,Z(P-t;R)$. The slot
$(\up,r)$ contributes $a\sum Z(P-t;R)$ over $t\in\nu_Q(r)\setminus\{v\}$, since two slots of one element
have entry $0$. The slot $(\dn,v)$ contributes $b\sum Z(P-t;R)$ over $t\in\nu_Q^-(v)\setminus\{r\}$, and
$(\dn,r)$, $(\up,v)$ contribute $0$. By Lemma~\ref{lem:book}(3) and its dual the sum is
$Z(P;KR)$.

\emph{Opposite sides, $r=v$.} All terms are $0$ by Lemma~\ref{lem:entries}: a slot of $r$ takes the basis vector of the
other slot of $r$ to $0$, and any other slot keeps the two slots of $r$.
\end{proof}

\begin{lemma}\label{lem:off-bound}
Let $Q$ be bound and $K=B$. Then $\Delta(w_r,w_s)\le0$ for $r\ne s$ in $m(Q)$.
\end{lemma}
\begin{proof}
Put $P=Q-r-s$ and $z_t=Z(P-t;R)\ge0$. Each $t\in m(Q)\setminus\{r,s\}$ contributes $z_t$. If $Q-r$ is
bound, then $r$ contributes $\sum_{t\in\nu_Q(r)}z_t$, as before, and the same holds for $s$. We subtract $Z(P;BR)$.

\emph{Case 1: $P$ is bound.} Then so are $Q-r$ and $Q-s$, and $Z(P;BR)=\sum_{t\in m(P)}z_t$. By
Lemma~\ref{lem:book}(2), $\Delta(w_r,w_s)=-\sum_{t\in\nu_Q(r,s)}z_t$.

\emph{Case 2: $L\cap Q=\{r,s\}$.} Now $Q-r$ and $Q-s$ are bound and $P$ is free. The contributions add up to
at most $\sum_{t\in m(P)}z_t=Z(P;AR)$, so
\[ \Delta(w_r,w_s)\le Z(P;AR)-Z(P;BR)=\sum_d\bigl(c_{d+1}(P)-c_d(P)\bigr)E_d(R).\]
As $|L|\ge2$, \eqref{H} says that $y$ is minimal, and Lemma~\ref{lem:counts}(3) shows that this is $\le0$.

\emph{Case 3: $L\cap Q=\{r\}$} (or $\{s\}$, by symmetry). This is the case of Theorem~\ref{thm:ks}. Now $Q-r$ and $P$ are free, and $Q-s$ is
bound. By Definition~\ref{def:T},
\[ T_rw_r=-\sum_{t\in m(Q)\setminus\{r\}}w_{(\up,t)}+\sum_{v\in M(Q-r)}w_{(\dn,v)},\qquad T_rw_s=w_{(\up,s)}.\]
We pair these in the free state $Q-r$. In the first sum the term $t=s$ gives a diagonal entry. In the second sum the term
$v=s$, if it occurs, gives $0$. By Lemma~\ref{lem:entries} the element $r$ contributes
\begin{equation}\label{eq:three}
 -\sum_{t\in m(Q)\setminus\{r,s\}}z_t\;-\sum_{t\in\nu_{Q-r}(s)}z_t\;+\sum_{v\in M(Q-r)\setminus\{s\}}z_v .
\end{equation}
The first sum cancels the contributions of the other elements $t\in m(Q)\setminus\{r,s\}$. The third sum
is over $M(P)$ and equals $Z(P;BR)$, by Lemma~\ref{lem:peel}(1) for the free state $P$, so it cancels
the term that we subtract. The element $s$ contributes $\sum_{t\in\nu_Q(s)}z_t$. As
$\nu_{Q-r}(s)=\nu_Q(s)\sqcup\nu_Q(r,s)$, what remains is
$\Delta(w_r,w_s)=-\sum_{t\in\nu_Q(r,s)}z_t\le0$.
\end{proof}

\begin{proposition}[Pullback]\label{prop:pull}
For all $g\in W_Q$,
$\displaystyle \Phi_Q(g,g;KR)\le\sum_{s}k_s\,\Phi_{Q-s}(T_sg,T_sg;R).$
\end{proposition}
\begin{proof}
We have to show $\Delta(g,g)\ge0$. A symmetric matrix $(\delta_{st})$ with zero row sums satisfies
\[ \sum_{s,t}\delta_{st}g_sg_t=-\tfrac12\sum_{s,t}\delta_{st}(g_s-g_t)^2,\]
which is $\ge0$ if the entries off the diagonal are $\le0$. Let $Q$ be free. By Lemma~\ref{lem:off-free} the
matrix of $\Delta$ is a direct sum of a block for the slots $(\up,u)$ and a block for the slots
$(\dn,v)$, and Lemma~\ref{lem:kernel} with $K'=A$ and $K'=B$ says that each block has zero row
sums. Let $Q$ be bound. By Lemma~\ref{lem:kernel} with $K'=A$, the row of $\last$ is zero. With $K'=B$, the
rest has zero row sums. Apply Lemma~\ref{lem:off-bound}.
\end{proof}

\section{One Bochner step}

The next lemma is the induction step of \cite{SvH} and \cite{CP}. We state it for vectors $w_s$ that need not
span the space, because of the extra coordinate $\last$.

\begin{lemma}\label{lem:bochner}
Let $\Phi$ be a symmetric bilinear form on a real vector space $W$. Let $S$ be a finite nonempty set,
$w_s\in W$ and $k_s>0$ for $s\in S$, and $\kappa=\sum_sk_sw_s$. Assume that
\begin{enumerate}
\item $p_s=\Phi(w_s,\kappa)>0$ for all $s$;
\item $\Phi(w_s,w_t)\ge0$ for $s\ne t$, and the graph on $S$ with an edge where $\Phi(w_s,w_t)>0$ is
connected;
\item $\Phi(g,g)\le\sum_sk_s\,\Phi(w_s,g)^2/p_s$ for all $g\in W$.
\end{enumerate}
Then $\Phi(g,g)\le0$ whenever $\Phi(g,\kappa)=0$.
\end{lemma}
\begin{proof}
Put $f_s=\sqrt{k_s/p_s}\,w_s$ and $q_s=\sqrt{k_sp_s}>0$. For $\xi\in\R^S$ let $F(\xi)=\sum_s\xi_sf_s$, and for
$g\in W$ let $\varphi(g)=(\Phi(f_s,g))_s\in\R^S$. Let $N$ be the matrix $(\Phi(f_s,f_t))$. Then
$\Phi(F(\xi),g)=\xi\cdot\varphi(g)$, $\varphi(F(\xi))=N\xi$, and (3) says $\Phi(g,g)\le|\varphi(g)|^2$. Moreover $F(q)=\kappa$ and
$Nq=\varphi(\kappa)=q$. From $Nq=q$ we get
\[ |\xi|^2-\xi\cdot N\xi=\tfrac12\sum_{s,t}N_{st}q_sq_t\Bigl(\frac{\xi_s}{q_s}-\frac{\xi_t}{q_t}\Bigr)^2\ge0,\]
and by (2) equality holds only for multiples of $q$. So $I-N$ is positive semidefinite with kernel $\R q$.

Let $\Phi(g,\kappa)=0$, that is, $q\cdot\varphi(g)=0$. Since $I-N$ is symmetric with kernel $\R q$, there is $\xi\in\R^S$ with $(I-N)\xi=\varphi(g)$. Put $h=g+F(\xi)$. Then $\varphi(h)=\varphi(g)+N\xi=\xi$, and (3) gives
$\Phi(h,h)\le|\xi|^2$. Hence
\[ \Phi(g,g)=\Phi(h,h)-2\xi\cdot\varphi(h)+\xi\cdot N\xi\le-\xi\cdot(I-N)\xi\le0.\qedhere\]
\end{proof}

\begin{lemma}\label{lem:rcs}
Let $\Phi$ be a symmetric bilinear form with $\Phi(g,g)\le0$ whenever $\Phi(g,\kappa)=0$. If
$\Phi(z,z)\ge0$, then $\Phi(g,z)^2\ge\Phi(g,g)\,\Phi(z,z)$ for all $g$.
\end{lemma}
\begin{proof}
Suppose $\Phi(g,z)^2<\Phi(g,g)\Phi(z,z)$. Then $\Phi(z,z)>0$ and $\Phi(g,g)>0$, and $\Phi$ is positive definite on the
span of $g$ and $z$, which has dimension two. This plane contains a nonzero vector $g'$ with
$\Phi(g',\kappa)=0$, and $\Phi(g',g')>0$ is a contradiction.
\end{proof}

\section{Free states}

\begin{proposition}\label{prop:free}
Let $Q$ be free, $|Q|\ge3$, let $R$ be a list of $|Q|-3$ parameters and $K$ a parameter. Then
\[ \Phi_Q(g,K;R)^2\ge\Phi_Q(g,g;R)\,\Phi_Q(K,K;R)\qquad(g\in W_Q).\]
\end{proposition}
\begin{proof}
Both sides are continuous in $R$, so we may assume that all parameters in $R$ are positive. Then $E_d(R)>0$ for
$0\le d\le|R|$. We use induction on $|Q|$.

\emph{$|Q|=3$.} Let $Q=\{u,v,y\}$. Here $R$ is empty and $Z(\{y\};R)=1$. If $u,v$ are incomparable, then there are no new
slots after a removal, and all diagonal entries are $0$. Let $\sigma_u(g)$ be the sum of $g$ over the slots of $u$. Then
$\Phi(g,h)=\sigma_u(g)\sigma_v(h)+\sigma_v(g)\sigma_u(h)$, and
$\Phi(g,h)^2-\Phi(g,g)\Phi(h,h)=(\sigma_u(g)\sigma_v(h)-\sigma_v(g)\sigma_u(h))^2$. If $u<v$, the only
possible slots are $(\up,u)$ and $(\dn,v)$. With one slot there is equality. With two, the matrix is
$\bigl(\begin{smallmatrix}p&1\\1&q\end{smallmatrix}\bigr)$ with $p,q\in\{0,1\}$. Its determinant is
$\le0$, and this gives the claim.

\emph{$|Q|\ge4$.} Write $R=K_1R_1$ and apply Lemma~\ref{lem:bochner} to $\Phi=\Phi_Q(\cdot,\cdot;R)$ and all slots of $Q$, with
$k_s$ as in the definition of the defect for $K_1$. So $\kappa=K_1$.

(1) By \eqref{e1} and \eqref{e0}, $p_s=\Phi_Q(w_s,K_1;R)=Z(Q-s;K_1K_1R_1)$. This is positive by Lemma~\ref{lem:counts}(1), as the list has length
$|Q-s|-1$.

(2) For slots $s,t$ of different elements the entry $Z(Q-s-t;R)$ is positive for the same reason. For the two slots of one element it is $0$. So
the graph is connected if, whenever $u$ has two slots, some other element has a slot. If $u$ has two slots, it is
incomparable to all other elements of $Q$. Take $w\in Q\setminus\{u,y\}$. A
minimal element below or equal to $w$ and a maximal element above or equal to $w$ are both different from
$u$. They are not both $y$, since otherwise $w=y$. So one of them has a slot. The same argument with any $w\neq y$ shows that slots
exist.

(3) Apply the induction hypothesis to $Q-s$, $R_1$, $K_1$ and the vector $T_sg$. By \eqref{e2}, \eqref{e1} and
\eqref{e3},
\[ \Phi_{Q-s}(T_sg,K_1;R_1)=\lambda_{Q-s}(T_sg;R)=\Phi_Q(w_s,g;R),\qquad
 \Phi_{Q-s}(K_1,K_1;R_1)=Z(Q-s;K_1K_1R_1)=p_s .\]
Hence $\Phi_{Q-s}(T_sg,T_sg;R_1)\le\Phi_Q(w_s,g;R)^2/p_s$. Multiply by $k_s$, sum over $s$, and use
Proposition~\ref{prop:pull}.

So $\Phi_Q(g,g;R)\le0$ whenever $\Phi_Q(g,K_1;R)=0$. As $\Phi_Q(K,K;R)=Z(Q;KKR)\ge0$, Lemma~\ref{lem:rcs}
with $z=K$ completes the induction.
\end{proof}

\section{Bound states}\label{sec:bound}

In a bound state the pullback inequality is available only for $K=B$. The parameter removed from the list must be $B$ in every step,
until the state is free. We cannot make $R$ positive, but we need positive entries for the connectedness in
Lemma~\ref{lem:bochner}. So we use lists $B^iR''$ with $R''$ positive, where $i$ is at least the number of steps, and
$R''$ is long enough to see a nonzero count. Such a list has length $|Q|-3$ only if $Q$ has many elements
that do not matter. They are provided by the set $T$ in Lemma~\ref{lem:counts}(1).

\begin{proposition}\label{prop:bound}
Let $T$ be as in Lemma~\ref{lem:counts}(1). Let $Q$ be bound, $n=|Q\setminus T|-1$, and
$R=B^iR''$ with $R''$ positive, $i\ge n$, $|R''|\ge n$ and $|R|=|Q|-3$. Then
\[ \Phi_Q(g,B;R)^2\ge\Phi_Q(g,g;R)\,\Phi_Q(B,B;R)\qquad(g\in W_Q).\]
\end{proposition}
\begin{proof}
We use induction on $n$. As $Q$ is bound, $n\ge1$. So $i\ge1$, $|Q|\ge5$, and $R=BR_1$ with $R_1=B^{i-1}R''$.
We apply Lemma~\ref{lem:bochner} to $\Phi=\Phi_Q(\cdot,\cdot;R)$, the slots $u\in m(Q)$, of which there is
at least one by Lemma~\ref{lem:counts}(1), and $k_u=1$. So $\kappa=B$. No element of $T$ is minimal in $Q$, because $y\in Q\setminus T$. So $m(Q)\cap T=\emptyset$.

\emph{Positivity.} Let $Q'\subseteq Q$ be a state and $R'=B^jR''$ for some $j\geq0$. Some $c_d(Q')$ is
positive, and $d\le|Q'\setminus T|-1\le n\le|R''|$ by Lemma~\ref{lem:counts}(1). As $E_d(R')=E_d(R'')>0$, we have $Z(Q';R')>0$. This gives (1), with
$p_u=Z(Q-u;BBR_1)$, and (2), as all entries $\Phi_Q(w_u,w_v;R)=Z(Q-u-v;R)$ with $u\ne v$ are positive.

(3) We claim that
\[ \Phi_{Q-u}(T_ug,T_ug;R_1)\,\Phi_{Q-u}(B,B;R_1)\le\Phi_{Q-u}(T_ug,B;R_1)^2 .\]
If $Q-u$ is free, this is Proposition~\ref{prop:free}. If $Q-u$ is bound, it is the induction hypothesis, with $n-1$ and
$i-1$ and the same $R''$, since $u\notin T$. For $n=1$ this does not occur, because $Q\setminus T$ then consists of $y$ and one
member of $L$. As in the proof of Proposition~\ref{prop:free} the right side is
$\Phi_Q(w_u,g;R)^2$ and the second factor is $p_u$. Sum over $u$ and use
Proposition~\ref{prop:pull} with $K=B$. Finally $\Phi_Q(B,B;R)=Z(Q;BBR)\ge0$, and Lemma~\ref{lem:rcs} applies with
$z=\kappa=B$.
\end{proof}

\section{Proofs of the theorems}\label{sec:end}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
\emph{$L=\emptyset$.} If $d+2\ge|V|$ then $c_{d+2}=0$. Otherwise apply Proposition~\ref{prop:free} with $Q=V$, $g=A$,
$K=B$ and $R=A^dB^{|V|-3-d}$. By \eqref{e3} and \eqref{eq:pure} the values $\Phi(A,A)$, $\Phi(A,B)$ and $\Phi(B,B)$ are $c_{d+2}$, $c_{d+1}$ and
$c_d$.

\emph{$L\ne\emptyset$.} Let $n=|V|-1$. If $d>n$ then $c_d=0$, so let $d\le n$. Let $V'$ be $V$ with a chain $T$ of
$n+2$ new elements above it. This changes neither the numbers $c_d$ nor \eqref{H}, and
$|V'|-3=2n$. For $\varepsilon>0$ apply Proposition~\ref{prop:bound} with $Q=V'$, $g=A$ and
$R_\varepsilon=B^n(1,\varepsilon)^d(\varepsilon,1)^{n-d}$. By \eqref{e3},
\[ Z(V';ABR_\varepsilon)^2\ge Z(V';AAR_\varepsilon)\,Z(V';BBR_\varepsilon).\]
As $\varepsilon\to0$ the list $R_\varepsilon$ tends to $B^nA^dB^{n-d}$, and \eqref{eq:pure} gives $c_{d+1}^2\ge c_{d+2}c_d$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ks}]
Take $V$ to be the poset and $L=\{x\}$. Then $c_d=N_{d+1}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gap}]
Let $V$ be the given poset $P$ with one new element $y$, where $y<z$ if $z\ge b$ for some $b\in Y$, and nothing is
below $y$. This is a partial order. Take $L=X$. If $y<a$ for some $a\in X$, then $b\le a<b$ for some $b\in Y$, which is impossible. Condition
\eqref{H} holds because $y$ is minimal. A linear extension of $V$ counted by $c_i$ gives, on removing $y$, a linear
extension of $P$ in which $i$ elements lie between the last member of $X$ and the place of $y$. Let $p$ be the position of
that last member, or $0$ if $X=\emptyset$. Then $y$ stands right after position $p+i\le n$. All members of $Y$ come later, so
$G>i$, also if $Y=\emptyset$. Conversely, a linear extension of $P$ with $G>i$ has exactly one place for $y$ with $i$ elements after
the last member of $X$, namely right after position $p+i\le n$. This place is before all of $Y$, and so before all elements above $y$. Hence $c_i=e(P)\,\PP(G>i)$, and Theorem~\ref{thm:main}
applies.
\end{proof}

\begin{example}[Condition \eqref{H} is needed]\label{ex:H}
Let $V=\{0,1,2,3,y\}$ with $0<1$, $0<2$ and $y$ above all others, and let $L=\{0,3\}$. Then
$(c_0,c_1,c_2)=(2,2,4)$ and $c_0c_2>c_1^2$. The proof breaks down in Case~2 of
Lemma~\ref{lem:off-bound}. For $Q=\{0,1,3,y\}$, $r=0$, $s=3$ and the empty list we have $P=\{1,y\}$ and $\Delta(w_0,w_3)=c_1(P)-c_0(P)=1>0$.
\end{example}

\section{The crossing gap}\label{sec:cross}

In this section we prove Theorem~\ref{thm:cross} with a second atlas of the same kind. Replace $X$ by the set of all elements below
or equal to a member of $X$. The position of the last member does not change, so we may assume that $X$ is a down-set of $S$.
Let $V=S\cup\{y\}$, where $y$ is above the elements of $X$ and incomparable to all others.

A \emph{state} is again a set $Q\subseteq V$ with $y\in Q$, but now we call it \emph{bound} if $Y\subseteq Q$ and \emph{free}
otherwise. For free $Q$ let $c_j(Q)$ be, as before, the number of linear extensions with exactly $j$ elements before $y$. For bound
$Q$ let $c_j(Q)$ be the number of linear extensions of $Q-y$ in which
\[ \text{(position of the last member of $X\cap Q$)}-\text{(position of the first member of $Y$)}\le j ,\]
where the position of the last member of $X\cap Q$ is taken to be $0$ if $X\cap Q=\emptyset$. In particular $c_j(V)=F_j$.

\begin{lemma}\label{lem:cross-rec}
If $Q$ is bound and $0\le j\le|Q|-2$, then $c_j(Q)=\sum_{u\in m(Q)}c_j(Q-u)$.
\end{lemma}
\begin{proof}
As $y$ is below nothing, $m(Q)$ is the set of minimal elements of $Q-y$. Split by the first element $u$ of the linear extension. If
$u\notin Y$, then $Q-u$ is bound, and removing $u$ lowers both positions by $1$, or else $X\cap Q\subseteq\{u\}$ and the
condition holds before and after. If $u\in Y$, then $Q-u$ is free. The condition says that
$X\cap Q$ lies in the first $j+1$ positions, that is, $X\cap(Q-u)$ lies in the first $j$ positions of the rest. The elements of
$Q$ below $y$ are those of $X\cap Q$, because $X$ is a down-set. So this says that $y$ can be inserted after the first $j$
elements of the rest, of which there are $|Q|-2\ge j$.
\end{proof}

\paragraph{The forms.} We take over the definitions of $Z(Q;R)$, $W_Q$, the constant vectors, $T_s$, $\lambda_Q$ and $\Phi_Q$ word for word, with the new meaning of bound, free
and $c_j$. If $Q$ is free, then so are all states contained in $Q$, and $c_j(Q)$ is the number of Section~2 for the poset $V$ and $L=\emptyset$, for which \eqref{H} holds. So all that was proved for free states applies,
in particular Lemma~\ref{lem:off-free} and Proposition~\ref{prop:free}.

Let $Q$ be bound and $u\in m(Q)$. Then $Q-u$ is bound if $u\notin Y$ and free if $u\in Y$, and $T_u$ is the map ``bound to bound'' or ``bound to free'' of Definition~\ref{def:T}. The second map can now occur for several $u$ at the same state.
Its formula does not depend on this. We go through the four lemmas that the pullback inequality rests on.

\emph{Lemma~\ref{lem:peel}\textup{(2)}} holds if $|R|\le|Q|-2$. Indeed, $E_d(BR)=E_d(R)$, which is $0$ for $d=|R|+1$. So
$Z(Q;BR)=\sum_{d\le|R|}c_d(Q)E_d(R)$, and Lemma~\ref{lem:cross-rec} applies to each term. The bound on $|R|$ is new. It is needed because Lemma~\ref{lem:cross-rec} can fail for $j=|Q|-1$, where $c_j(Q-u)=0$ for $u\in Y$. We use this part only with $|R|=|Q|-2$, below for $Q$ and in Lemma~\ref{lem:cross-off} for $P$.

\emph{Lemma~\ref{lem:const}.} We first check that $T_uK=K$ for $K=(a,b)$. For $u\notin Y$ the vector has $b$ at the slots and $a$ at $\last$, before and after. For $u\in Y$ the values of $T_uK$ are $a+b-b=a$ at the old slots $(\up,t)$, $a$ at the new ones, and
$b$ at the slots $(\dn,v)$. This is the vector $K$ of the free state $Q-u$. For \eqref{e0} let $|R|=|Q|-2$. This is the largest length allowed in Lemma~\ref{lem:peel}(2), which gives
\[ \lambda_Q(K;R)=b\sum_{u\in m(Q)}Z(Q-u;R)+a\,Z(Q;AR)=b\,Z(Q;BR)+a\,Z(Q;AR)=Z(Q;KR). \]
Equation \eqref{e1} is the definition. For \eqref{e2} let $|R|=|Q|-3$. Then $|R|=|Q-u|-2$, and \eqref{e0} holds for $Q-u$, bound or free, with the list $R$, and for $Q$ with the list $AR$. So
\[ \Phi_Q(h,K;R)=\sum_{u\in m(Q)}h(u)\,Z(Q-u;KR)+h(\last)\,Z(Q;AKR)=\lambda_Q(h;KR). \]
Equation \eqref{e3} follows from \eqref{e2} and \eqref{e0}.

\emph{Lemma~\ref{lem:entries}.} We need the symmetry of $\Phi_Q$ and the entries of different slots. Let $u\ne t$ in $m(Q)$. Then $T_uw_t$ is the basis vector of the slot of $t$ in $Q-u$. This holds for both maps, since $w_t$ is $0$ at $u$ and at $\last$. By
\eqref{e1}, $\Phi_Q(w_u,w_t;R)=Z(Q-u-t;R)$, which is symmetric in $u$ and $t$, because the counts depend only on the set $Q\setminus\{u,t\}$. As $w_\last=A$, \eqref{e1} and \eqref{e0} give $\Phi_Q(w_u,w_\last;R)=Z(Q-u;AR)$, and by definition
$\Phi_Q(w_\last,w_u;R)=\lambda_Q(w_u;AR)=Z(Q-u;AR)$.

\emph{Lemma~\ref{lem:kernel}} for $K=B$. Let $|R|=|Q|-4$. We have $B=\sum_{u\in m(Q)}w_u$. By \eqref{e2} for $Q-u$ and \eqref{e1} for $Q$, $\Phi_{Q-u}(T_uh,K';R)=\lambda_{Q-u}(T_uh;K'R)=\Phi_Q(w_u,h;K'R)$. We sum over $u$ and use the symmetry and
\eqref{e2}, and get $\Phi_Q(h,B;K'R)=\lambda_Q(h;BK'R)=\Phi_Q(h,K';BR)$. So $\Delta(h,K')=0$.

\begin{lemma}\label{lem:cross-off}
Let $Q$ be bound, $K=B$ and $r\ne s$ in $m(Q)$. Then $\Delta(w_r,w_s)\le0$.
\end{lemma}
\begin{proof}
Let $P=Q-r-s$ and $z_t=Z(P-t;R)\ge0$. As before, each $t\in m(Q)\setminus\{r,s\}$ contributes $z_t$, whether $t\in Y$ or not. If $r,s\notin Y$, the
computation is that of Case~1 of Lemma~\ref{lem:off-bound}, and if exactly one of them is in $Y$, it is that of Case~3. In both cases
$\Delta(w_r,w_s)=-\sum_{t\in\nu_Q(r,s)}z_t$.

Let $r,s\in Y$. Then $Q-r$, $Q-s$ and $P$ are free. The contribution of $r$ is \eqref{eq:three}, and that of $s$ is the same with $r$ and $s$ exchanged. We have
$M(Q-r)\setminus\{s\}=M(Q-s)\setminus\{r\}=M(P)$, and $\sum_{v\in M(P)}z_v=Z(P;BR)$ is also the term that we subtract. By
Lemma~\ref{lem:book}(2) the sum of all terms is
\begin{align*}
 \Delta(w_r,w_s)&=-\sum_{t\in m(Q)\setminus\{r,s\}}z_t-\sum_{t\in\nu_Q(r)}z_t-\sum_{t\in\nu_Q(s)}z_t-2\sum_{t\in\nu_Q(r,s)}z_t+Z(P;BR)\\
 &=Z(P;BR)-Z(P;AR)-\sum_{t\in\nu_Q(r,s)}z_t .
\end{align*}
Here $Z(P;BR)-Z(P;AR)=\sum_j\bigl(c_j(P)-c_{j+1}(P)\bigr)E_j(R)$ with $j\le|R|=|P|-2$. The element $y$ is maximal in $P$. So in a linear
extension with $j\le|P|-2$ elements before $y$ we can exchange $y$ with the next element, and $c_j(P)\le c_{j+1}(P)$.
\end{proof}

So the proof of Proposition~\ref{prop:pull} applies, and the pullback inequality holds for free states, and for bound states with $K=B$.

\begin{proof}[Proof of Theorem~\ref{thm:cross}]
Let $n=|S|$. If $j+2>n$ then $F_{j+1}=F_{j+2}=e(S)\ge F_j$, since two positions differ by at most $n-1$. Let $j+2\le n$. Let $T$ be a chain of $n+2$ new elements above all of $S$. We apply the
definitions of this section to the poset $S\cup T$ and the same sets $X$, $Y$. This does not change $F_j$. Now $V=S\cup T\cup\{y\}$, the elements of $T$ are incomparable to $y$, and $|V|-3=2n$, while $S$ and $n$ keep their meaning.

We show for bound $Q\supseteq T$ and $R=B^iR''$, where $R''$ is positive, $i\ge|Q\cap S|$, $|R''|\ge n$ and $|R|=|Q|-3$, that
\[ \Phi_Q(g,B;R)^2\ge\Phi_Q(g,g;R)\,\Phi_Q(B,B;R)\qquad(g\in W_Q), \]
by induction on $|Q\cap S|\geq1$. The proof is that of Proposition~\ref{prop:bound}. The set $m(Q)$ is nonempty and contained in $S$. Lemma~\ref{lem:counts}(1) does not apply, as $T$ is not above $y$. Instead, let $Q'\supseteq T$ be a state in $Q$ and $q=|Q'\cap S|\le n\le|R''|$. Then
$c_q(Q')>0$: if $Q'$ is free, put $y$ directly after $Q'\cap S$, and if $Q'$ is bound, the condition in the definition of $c_q(Q')$ always holds. So
$Z(Q';B^\ell R'')>0$ for $\ell\ge0$. For (3) in Lemma~\ref{lem:bochner} we use Proposition~\ref{prop:free} if $Q-u$ is free and the induction hypothesis if it is bound. If
$|Q\cap S|=1$ then $Q\cap S=Y$ and $Q-u$ is free.

Take $Q=V$, $g=A$ and $R_\varepsilon=B^n(1,\varepsilon)^j(\varepsilon,1)^{n-j}$, and let $\varepsilon\to0$. By \eqref{e3} and \eqref{eq:pure} this gives $F_{j+1}^2\ge F_{j+2}F_j$.
\end{proof}

\begin{remark}[Mixed volumes]\label{rem:mixed}
Let $n=|S|$, let $\mathcal O\subset[0,1]^S$ be the polytope of order-preserving maps, and for $0\le\tau\le1$ let $K_\tau$ be the set of $z\in\mathcal O$ with $\max_Xz-\min_Yz\le\tau$. Then $K_\tau=(1-\tau)K_0+\tau\mathcal O$. The inclusion $\supseteq$ is clear.
Conversely, let $z\in K_\tau$ and choose $h$ between $\max(0,\max_Xz-\tau)$ and $\min(\min_Yz,1-\tau)$. Put $v_a=\min(\tau,\max(0,z_a-h))$. Then $v\in\tau\mathcal O$ and $z-v\in(1-\tau)\mathcal O$, and $z-v$ is at most $h$ on $X$ and at least $h$ on $Y$. So $z-v\in(1-\tau)K_0$. On the simplex
of a linear extension in which the difference of positions in Theorem~\ref{thm:cross} is $m\ge1$, $\max_Xz-\min_Yz$ is a sum of $m$ of the $n+1$ spacings of $n$ uniform points, and it is at most $\tau$ with probability $\sum_{j\ge m}\binom nj\tau^j(1-\tau)^{n-j}$. For $m\le0$ the probability is $1$. Summing over the
linear extensions, we get
\[ n!\,|K_\tau|=\sum_{j=0}^n\binom nj(1-\tau)^{n-j}\tau^jF_j ,\]
and so $F_j$ is $n!$ times the mixed volume of $n-j$ copies of $K_0$ and $j$ copies of $\mathcal O$. 

The same method applies to Theorem~\ref{thm:gap}. Let $n$, $X$, $Y$ and $G$ be as there, let $\mathcal O$ be the order polytope, and let $K$ be the set of $z\in\mathcal O$ that are $0$ on $X$ and $1$ on $Y$. Put $a=\max_Xz$ and $b=\min_Yz$, with $a=0$ if $X=\emptyset$ and $b=1$ if $Y=\emptyset$. Then
$\{z\in\mathcal O:b-a\ge\tau\}=(1-\tau)\mathcal O+\tau K$. Here $\supseteq$ holds because $X$ is below $Y$. For $\subseteq$ put $v_i=\min(\tau,\max(0,z_i-a))$. Then $v\in\tau K$, and $z-v\in(1-\tau)\mathcal O$ since $a\le1-\tau$.
On the simplex of a linear extension $b-a$ is a sum of $G$ spacings, and it is at least $\tau$ with probability $\sum_{i<G}\binom ni\tau^i(1-\tau)^{n-i}$. So $\PP(G>i)$ is the mixed volume of $n-i$ copies of $\mathcal O$ and $i$ copies of $K$, divided by $|\mathcal O|$. This remark is not used in the paper.
\end{remark}

\section{Equality is inherited}\label{sec:inherit}

We return to the states of Section~2, with $L=\{x\}$. So $c_d(Q)$ counts the linear extensions of $Q$ with exactly $d$ elements between $x$ and $y$, in this order, if $Q$ is
bound, and those with exactly $d$ elements before $y$ if $Q$ is free. We write $Q_{<a}$ for the set of elements of $Q$ below $a$, and similarly $Q_{>a}$ and $Q_{a<\cdot<b}$.

\begin{lemma}\label{lem:vanish}
Let $d\ge0$.
\begin{enumerate}
\item If $Q$ is bound, then $c_d(Q)>0$ if and only if $|Q_{x<\cdot<y}|\le d$ and $|Q_{<x}|+|Q_{>y}|\le|Q|-2-d$.
\item If $Q$ is free, then $c_d(Q)>0$ if and only if $|Q_{<y}|\le d\le|Q|-1-|Q_{>y}|$.
\end{enumerate}
\end{lemma}
\begin{proof}
The conditions are clearly necessary. Part (1) is \cite[Lemma~1.2]{vHYZ}, and \cite[Theorem~8.5]{CPP} for $x<y$. For a proof, let $D$ consist of the elements below $x$ and the elements below $y$ that are not above or equal to $x$. This is a down-set
without $x$ and $y$. So there is a linear extension that begins with $D$, $x$, $Q_{x<\cdot<y}$, $y$. If an element before $x$ is not below $x$, then the last such
element can be moved to the place directly after $x$, since all elements that it passes are $x$ or below $x$. In the same way an element after $y$ that is not above $y$ can be moved to the place
directly before $y$. Each move increases the number of elements between $x$ and $y$ by one, until only $Q_{<x}$ and $Q_{>y}$ are outside. For (2) begin with $Q_{<y}$, $y$ and move elements from after $y$ to the place before $y$.
\end{proof}

We say that \emph{equality holds at $(Q,d)$ with ratio $\theta$} if $c_d(Q)>0$, $\theta>0$, $c_{d+1}(Q)=\theta c_d(Q)$ and $c_{d+2}(Q)=\theta^2c_d(Q)$. If
$c_{d+1}(Q)>0$, this is the case for some $\theta$ if and only if $c_{d+1}(Q)^2=c_d(Q)c_{d+2}(Q)$.

\begin{lemma}\label{lem:kernel-eq}
Let equality hold at $(Q,d)$ with ratio $\theta$. Then $c_{d+1}(Q-s)=\theta\,c_d(Q-s)$ for every slot $s$ of $Q$.
\end{lemma}
\begin{proof}
Let $Q$ be free. As $c_{d+2}(Q)>0$ we have $d\le|Q|-3$. Let $R=A^dB^{|Q|-3-d}$. If $Q$ is bound, let $n=|Q|-1$. Then $d\le n$, since $c_{d+2}(Q)>0$ gives $d\le|Q|-4$. Add a chain $T$ of $n+2$ elements above $Q$, and let $R=B^nA^dB^{n-d}$. From here on
$\Phi_Q$ and $W_Q$ are those of $Q\cup T$. This state has the same minimal elements as $Q$, and the numbers $c_j$ of $Q$ and of $Q-s$ are not changed by $T$, so we compute them without $T$. In both cases Propositions~\ref{prop:free} and~\ref{prop:bound}, the latter in the limit
$\varepsilon\to0$ of the lists $R_\varepsilon$ of Section~\ref{sec:end}, give
\begin{equation}\label{eq:limit}
 \Phi_Q(h,B;R)^2\ge\Phi_Q(h,h;R)\,\Phi_Q(B,B;R)\qquad(h\in W_Q).
\end{equation}
Let $g=A-\theta B\in W_Q$. By \eqref{e3} and \eqref{eq:pure}, $\Phi_Q(B,B;R)=c_d(Q)>0$, $\Phi_Q(g,B;R)=c_{d+1}(Q)-\theta c_d(Q)=0$ and
$\Phi_Q(g,g;R)=c_{d+2}(Q)-2\theta c_{d+1}(Q)+\theta^2c_d(Q)=0$. By \eqref{eq:limit}, $\Phi_Q(\cdot,\cdot;R)$ is negative semidefinite on the space of all $h$ with $\Phi_Q(h,B;R)=0$. The vector $g$ is in this space
and $\Phi_Q(g,g;R)=0$, so $\Phi_Q(g,h;R)=0$ for all $h$ in it. As also $\Phi_Q(g,B;R)=0$, this holds for all $h\in W_Q$. Since $T_sg=A-\theta B$, \eqref{e1} and \eqref{e0} give
\[ 0=\Phi_Q(w_s,g;R)=Z(Q-s;AR)-\theta Z(Q-s;BR)=c_{d+1}(Q-s)-\theta c_d(Q-s).\qedhere\]
\end{proof}

\begin{lemma}[Inheritance]\label{lem:inherit}
Let equality hold at $(Q,d)$ with ratio $\theta$.
\begin{enumerate}
\item Let $Q$ be free. If $d\le|Q|-4$, then equality holds at $(Q-v,d)$ with ratio $\theta$ for all $v\in M(Q)$. If $d\ge1$, then equality holds at
$(Q-u,d-1)$ with ratio $\theta$ for all $u\in m(Q)$.
\item Let $Q$ be bound and $x$ not minimal in $Q$. Then equality holds at $(Q-u,d)$ with ratio $\theta$ for all $u\in m(Q)$.
\item Let $Q$ be bound and $x$ minimal in $Q$. Then $|Q_{<y}\setminus\{x\}|\ne d+1$. If $|Q_{<y}\setminus\{x\}|\le d$, then equality holds at $(Q-u,d)$ with ratio $\theta$ for all $u\in m(Q)$, including $u=x$.
\end{enumerate}
\end{lemma}
\begin{proof}
We remove elements of one kind: all $v\in M(Q)$ or all $u\in m(Q)$. For such an element $s$ write $a_j(s)=c_j(Q-s)$. By Lemma~\ref{lem:kernel-eq}, $a_{d+1}(s)=\theta a_d(s)$. By Theorem~\ref{thm:main} for $Q-s$ the
sequence $a_j(s)$ is log-concave.

\emph{The index $d$ is kept.} This is (2), (3) and the first part of (1). Suppose that $a_d(s)>0$ for all $s$. Then $a_{d+2}(s)\le a_{d+1}(s)^2/a_d(s)=\theta^2a_d(s)$. By \eqref{eq:recb}, or by Lemma~\ref{lem:counts}(2) with $d+2\le|Q|-2$ if $Q$ is free, the
sums of the two sides over $s$ are $c_{d+2}(Q)$ and $\theta^2c_d(Q)$. These are equal. So $a_{d+2}(s)=\theta^2a_d(s)$ for all $s$, which is equality at $(Q-s,d)$.

\emph{The index is lowered.} This is the second part of (1). Suppose that $a_{d+1}(u)>0$ for all $u\in m(Q)$. Then $a_d(u)>0$ and $a_{d-1}(u)\le a_d(u)^2/a_{d+1}(u)=a_d(u)/\theta$. By \eqref{eq:recf} the sums over $u$ are $c_d(Q)$ and $c_{d+1}(Q)/\theta$, which are
equal. So $a_{d-1}(u)=a_d(u)/\theta$ for all $u$, which is equality at $(Q-u,d-1)$.

It remains to check that these numbers are positive. We have $c_d(Q),c_{d+1}(Q),c_{d+2}(Q)>0$, and use Lemma~\ref{lem:vanish}.

(1) We need $c_d(Q-v)>0$ in the first part and $c_{d+1}(Q-u)>0$ in the second. Both hold because $|Q_{<y}|\le d$ and $|Q_{>y}|\le|Q|-3-d$.

(2) We need $c_d(Q-u)>0$ for $u\in m(Q)$, $u\ne x$. This holds because $|Q_{x<\cdot<y}|\le d$ and, as $c_{d+1}(Q)>0$, $|Q_{<x}|+|Q_{>y}|\le|Q|-3-d$.

(3) For $u\ne x$ the argument is the same. The state $Q-x$ is free, and the elements below $y$ in it are those of $Q_{<y}\setminus\{x\}$. As $|Q_{>y}|\le|Q-x|-2-d$, the number $c_d(Q-x)$ is positive if and only if
$|Q_{<y}\setminus\{x\}|\le d$. If this set had $d+1$ elements, then $c_{d+1}(Q-x)>0=c_d(Q-x)$, which contradicts Lemma~\ref{lem:kernel-eq}.
\end{proof}

Reversing the order and exchanging $x$ and $y$ does not change the numbers $c_d(Q)$ of a bound state. So (2) and (3) have dual forms, in which maximal elements are removed.

\begin{lemma}\label{lem:free-eq}
Let equality hold at $(Q,d)$ with ratio $\theta$, where $Q$ is free. Then $\theta=1$, and in each linear extension of $Q$ with exactly $d+1$ elements before $y$ the element $y$ has two neighbours, both incomparable to $y$.
\end{lemma}
\begin{proof}
Let $f$ be such a linear extension. There are $|Q|-2-d$ elements after $y$, and this is at least $1$ as $c_{d+2}(Q)>0$. Remove the last element of $f$ until only one is left after $y$, and then the first element until only one
is left before $y$. By Lemma~\ref{lem:inherit}(1) equality with ratio $\theta$ is preserved, and at the end it holds at $(\{p,y,s\},0)$, where $p$ and $s$ are the neighbours of $y$ in $f$. As $c_0$ and $c_2$ are positive for this state, $y$
can be first and can be last. So it is incomparable to $p$ and $s$, and $c_0=c_1=c_2$.
\end{proof}

\section{The equality cases}\label{sec:eq}

\begin{proof}[Proof of Theorem~\ref{thm:eq}]
Let $N_k>0$ and $d=k-2$, so that $N_{k-1},N_k,N_{k+1}$ are $c_d,c_{d+1},c_{d+2}$ for the state $P$, with $V=P$ and $L=\{x\}$. By the neighbours of an element in a linear extension we mean the elements directly before and after it.

\medskip
\noindent\textbf{The conditions are sufficient.}
\emph{Flat case.} Suppose that both neighbours of $z$ are always incomparable to $z$. In a linear extension counted by $N_k$ we can exchange $z$ with either neighbour. As $k\ge2$, neither of them is $x$ or $y$. The two exchanges are injective and show $N_k\le N_{k-1}$ and
$N_k\le N_{k+1}$. With $N_{k-1}N_{k+1}\le N_k^2$ the three numbers are equal.

\emph{Doubling case.} Let the conditions of (3) hold. If $z<x$, then (E$_k$) gives $P_{z<\cdot<y}\ne\emptyset$, as $k\ge2$, so $z<y$. Dually all elements above $y$ are above $x$. Hence
$P\setminus\{x,y\}$ is the disjoint union of $D=P_{<y}\setminus\{x\}$ and $U=P_{>x}\setminus\{y\}$. By (E$_k$) we have $|D|\ge k$, and if $z<x$ then at least $k$ elements of $D$ are above $z$. So the last
$k$ elements of any linear extension of $D$ are not below $x$. Dually $|U|\ge k$, and the first $k$ elements of any linear extension of $U$ are not above $y$.
Let $1\le\ell\le k+1$. We claim that the linear extensions of $P$ with $y$ exactly $\ell$ places after $x$ correspond to the triples $(f,f',\omega)$, where $f$ and $f'$ are linear extensions of $D$ and $U$, and $\omega$ is a word of length $\ell-1$ in two letters. All of
$D$ comes before $y$ and all of $U$ after $x$. So a linear extension of $P$ is determined by its restrictions to $D$ and $U$ and by the word that says which of the $\ell-1$ elements between $x$ and $y$ are in $D$. Conversely, a triple
gives an order in which the last $i$ elements of $f$ and the first $i'$ elements of $f'$ stand between $x$ and $y$, with $i+i'=\ell-1\le k$. By the above it respects all relations with $x$ and $y$. No element of $U$ is below an
element of $D$, since such elements would lie between $x$ and $y$. Suppose that $w\in D$, $u\in U$ and $w<u$, but $u$ comes first. Then both are between $x$ and $y$. So $w$ is incomparable to $x$ and $u$ to $y$, and $|P_{w<\cdot<y}|\le i-1$, $|P_{x<\cdot<u}|\le i'-1$, with sum
at most $k-2$. This contradicts (C$_k$). So $N_\ell=2^{\ell-1}e(D)e(U)$ for $\ell\le k+1$.

\medskip
\noindent\textbf{Necessity: the ratio is $1$ or $2$.} Let equality hold at $(P,d)$ with ratio $\theta$. Put
\[ D_0=P_{<y}\setminus(P_{<x}\cup\{x\}),\qquad U_0=P_{>x}\setminus(P_{>y}\cup\{y\}). \]

\emph{Case 1: $|D_0|\le k-1$.} Let $f$ be a linear extension counted by $N_k$. Remove its first elements one by one, up to and including $x$. When $x$ is minimal, all of $P_{<x}$ has been removed. So the elements other than $x$
that are left below $y$ belong to $D_0$. There are at most $d+1$ of them, and by Lemma~\ref{lem:inherit}(3) at most $d$. So Lemma~\ref{lem:inherit}(2),(3) applies at every step, and equality holds with ratio $\theta$ at a free state. By Lemma~\ref{lem:free-eq}, $\theta=1$ and the
neighbours of $y$ in $f$ are incomparable to $y$. Note that $x$ is not a neighbour of $y$, since $k\ge2$. So the condition in (2) holds with $z=y$.

\emph{Case 2: $|U_0|\le k-1$.} By duality $\theta=1$, and the condition in (2) holds with $z=x$.

\emph{Case 3: $|D_0|\ge k$ and $|U_0|\ge k$.} We show that $\theta=2$. Remove the elements of $P_{<x}$ from below and then those of $P_{>y}$ from above. These sets are disjoint because $y\not<x$. By Lemma~\ref{lem:inherit}(2) and its dual, equality
holds with ratio $\theta$ at a state $Q$ in which $x$ is minimal and $y$ is maximal, with $Q_{<y}\setminus\{x\}=D_0$ and $Q_{>x}\setminus\{y\}=U_0$. Let $S=Q\setminus\{x,y\}$. Then $D_0$ is a down-set and $U_0$ an up-set of $S$.

For a linear extension $\sigma$ of $S$ let $p$ be the position of the last member of $D_0$, let $q$ be the number of elements before the first member of $U_0$, and $J(\sigma)=p-q$. The linear extensions of $Q$ in which $x$ comes before $y$ arise, each exactly once, from those of $S$
by inserting $x$ after the first $i$ elements of $\sigma$ and $y$ after the first $i'$ elements, where $i\le i'$, $i\le q$ and $i'\ge p$, with $x$ directly before $y$ if $i=i'$. If $x$ and $y$ are incomparable, there can be others with $y$ before $x$. They are not counted in $c_j(Q)$. Let $0\le j\le k$ and count those with $i'=i+j$. Since $p\ge|D_0|\ge j$ and $q\le|S|-|U_0|\le|S|-j$, the conditions $i\ge0$ and $i'\le|S|$ follow from $p-j\le i\le q$. So
there are $\max(0,j+1-J(\sigma))$ of them, and
\begin{equation}\label{eq:window}
 c_j(Q)=\sum_\sigma\max(0,j+1-J(\sigma))=\sum_{t\le j}H(t),\qquad H(t)=\#\{\sigma:J(\sigma)\le t\}\qquad(0\le j\le k).
\end{equation}

\emph{Reduction to $d=0$.} As $c_d(Q)>0$, we have $H(t)>0$ for some $t\le d$, and so for all larger $t$. By \eqref{eq:window}, $H(d+1)=(\theta-1)c_d(Q)$, so $\theta>1$, and
$H(d+2)=(\theta-1)c_{d+1}(Q)=\theta H(d+1)$. The inequality $J\le t$ says that the position of the last member of $D_0$ minus that of the first member of $U_0$ is at most $t-1$. So by Theorem~\ref{thm:cross}, with $X=D_0$ and $Y=U_0$, which may intersect, the sequence $H(1),H(2),\dots$ is
log-concave. It is nondecreasing, and $H(d+2)=\theta H(d+1)>0$. Hence $H(t+1)\ge\theta H(t)$ for $1\le t\le d+1$, and
\begin{equation}\label{eq:shift}
 \theta c_{d+1}(Q)=c_{d+2}(Q)=c_1(Q)+\sum_{t=1}^{d+1}H(t+1)\ge c_1(Q)+\theta\bigl(c_{d+1}(Q)-c_0(Q)\bigr).
\end{equation}
So $c_1(Q)\le\theta c_0(Q)$. If $c_0(Q)=0$, then $c_1(Q)=0$ and $H(1)=0$. Let $t_0$ be the first $t$ with $H(t)>0$. Then $2\le t_0\le d$, and $H(t_0)>\theta H(t_0-1)$ makes \eqref{eq:shift} strict, a contradiction. So $c_0(Q)>0$. By \eqref{eq:window} $c_j(Q)>0$ for $0\le j\le k$, and
Theorem~\ref{thm:main} gives $c_1(Q)\ge\theta c_0(Q)$. So there is equality in \eqref{eq:shift}, and
\begin{equation}\label{eq:geo}
 c_1(Q)=\theta c_0(Q),\qquad H(t+1)=\theta H(t)\quad(1\le t\le d+1).
\end{equation}

\emph{The value of $\theta$.} As $c_0(Q)>0$, no element lies between $x$ and $y$ in $Q$, that is, $D_0\cap U_0=\emptyset$. If $J(\sigma)=1$, the last member of $D_0$ would be the first member of $U_0$. So $H(1)=H(0)$, and
\eqref{eq:geo} gives $H(0)=H(1)=c_1(Q)-c_0(Q)=(\theta-1)c_0(Q)>0$. If $J(\sigma)=2$, then the first member $u$ of $U_0$ stands directly before the last member $w$ of $D_0$. We have $u\not<w$, since otherwise $x<u<w<y$. If we exchange $u$ and $w$, we get a linear
extension with $J=0$, in which $w$ stands directly before $u$. These are again the last member of $D_0$ and the first member of $U_0$, so exchanging them back recovers $\sigma$, and the map is injective. Hence
\[ (\theta-1)H(0)=H(2)-H(1)=\#\{J=2\}\le\#\{J=0\}=H(0)-H(-1). \]
Put $\eta=H(-1)/H(0)$. Then $\theta-1\le1-\eta$, so $\eta<1$. For $i\ge0$ the number $H(-i)$ counts the $\sigma$ in which all of $D_0$ comes before all of $U_0$ with at least $i$ elements in between. As $H(0)>0$, there is such a $\sigma$ for $i=0$, so we may add the relations
$a<b$ for $a\in D_0$, $b\in U_0$ to $S$. The new poset has $H(0)$ linear extensions, and $H(-i)=H(0)\,\PP(G>i)$ with $G=1-J$ as in Theorem~\ref{thm:gap}. So $H(0),H(-1),H(-2),\dots$ is log-concave. So $H(-i)\le\eta^iH(0)$, and
\[ c_0(Q)=\sum_{i\ge0}H(-i)\le\frac{H(0)}{1-\eta}, \]
with strict inequality if $\eta>0$, since only finitely many terms are nonzero. In that case $\theta-1=H(0)/c_0(Q)>1-\eta$, a contradiction. So $\eta=0$, $c_0(Q)=H(0)$ and $\theta=2$.

This proves (1) and the first equivalence in (2).

\medskip
\noindent\textbf{Necessity: the poset in the doubling case.} Let $\theta=2$. Then we are in Case~3, and we keep the notation. Let $C=S\setminus(D_0\cup U_0)$. Both $D_0$ and $D_0\cup C$ are down-sets of $S$, so some $\sigma$ consists of $D_0$, then $C$, then $U_0$, and
$J(\sigma)=-|C|$. As $H(-1)=0$, $C=\emptyset$. Elements of $P$ that are between $x$ and $y$, or incomparable to both, are in $D_0\cap U_0$ or in $C$. So there are none.

\emph{Condition} (C$_k$). We have $H(0)=e(D_0)e(U_0)$, and by \eqref{eq:window} and \eqref{eq:geo} $c_k(Q)=2^kc_0(Q)=2^ke(D_0)e(U_0)$. A linear extension of $Q$ with $k$ elements between $x$ and $y$ is determined by its restrictions $f,f'$ to $D_0,U_0$ and a word of length $k$ in two letters. So every
triple occurs, also the one whose word puts $k-i$ elements of $U_0$ before $i$ elements of $D_0$. Hence, for all $f$, $f'$ and $0\le i\le k$, no one of the last $i$ elements of $f$ is below one of the first $k-i$ elements of $f'$. Now let $w\in P_{<y}$ be incomparable to $x$ and $u\in P_{>x}$ incomparable to $y$, with $w<u$. Then $w\in D_0$ and $u\in U_0$. The sets
$P_{w<\cdot<y}$ and $P_{x<\cdot<u}$ consist of the elements of $D_0$ above $w$ and of the elements of $U_0$ below $u$. Let $a$ and $b$ be their sizes. Choose $f$ with only $a$ elements after $w$: first the other elements of $D_0$ that are not above $w$, then $w$, then those above it. Dually choose $f'$ with only $b$ elements before $u$. If $a+b\le k-2$, then with $i=a+1$ the element $w$ is among the last $i$ of $f$
and $u$ is among the first $k-i\ge b+1$ of $f'$, a contradiction.

\emph{Condition} (E$_k$). As $|D_0|\ge k$, we have $|P_{<y}\cup\{x\}|>k$. Now let $z<x$, and let $R$ consist of the elements of $P$ that are above or equal to $z$ or to $y$. Its complement is a down-set. We remove it from below, one minimal element at a time. Since $z$ stays below $x$, Lemma~\ref{lem:inherit}(2) applies at every step, and equality holds with ratio $2$ at $(R,d)$.
Case~1 for the poset $R$ shows that at least $k$ elements $w\ne x$ of $R$ satisfy $w<y$ and $w\not<x$. They are not above or equal to $y$, so they are above or equal to $z$, and they are not $z$, since $z<x$. Hence $|P_{z<\cdot<y}\cup\{x\}|>k$.
Condition (E$^*_k$) is dual. This proves (3).

\medskip
\noindent\textbf{The second equivalence in (2).} By duality it is enough to show that the condition on neighbours holds for $z=y$ if and only if (M$^*_k$) and (E$^*_k$) hold.

Let (M$^*_k$) and (E$^*_k$) hold, and take a linear extension with $y$ exactly $k$ places after $x$. By (E$^*_k$) at least $k$ elements other than $y$ are above $x$. Only $k-1$ stand between $x$ and $y$, so $y$ is not last. Let $v$ be the next element after $y$. If $v>y$, then $P_{x<\cdot<v}\cup\{y\}$ is contained in the set of the $k$ elements between $x$ and
$v$, against (E$^*_k$). Let $u$ be the element just before $y$. Then $u\ne x$ as $k\ge2$, and $u\not<x$. If $u<y$, then the elements above $u$ are among $y$ and the elements after $y$, and $|P_{>u}|+|P_{<x}|\le n-k$, against (M$^*_k$).

Conversely, let the condition on neighbours hold for $z=y$. By sufficiency $N_{k-1}=N_k=N_{k+1}>0$. If $b$ covers $a$ in $P$, we can merge $a$ and $b$ to one element and take the transitive closure. This gives a poset $P'$, since a cycle would give an element strictly between $a$ and $b$. Its linear extensions correspond to those of $P$ in which $b$ is directly after $a$. The elements below the merged element are those below $a$ or $b$, and
those above it are those above $a$ or $b$, always without $a$ and $b$. A new relation between two other elements passes through the merged element. So if this element is not below $x$, then $P'_{<x}=P_{<x}$.

Suppose that (M$^*_k$) fails for some $u<y$ with $u\ne x$, $u\not<x$. The set $P_{>u}$ does not grow if $u$ is replaced by a larger element, so we may assume that $y$ covers $u$. Merge $u$ and $y$ to $y'$. The merged element is not below $x$, so $P'_{<x}=P_{<x}$. Moreover $P'_{>y'}=P_{>u}\setminus\{y\}$, and
$P'_{x<\cdot<y'}=P_{x<\cdot<y}\setminus\{u\}$ has at most $k-2$ elements, as $N_{k-1}>0$. As (M$^*_k$) fails, $|P'_{<x}|+|P'_{>y'}|\le n-k-1=|P'|-2-(k-2)$. By Lemma~\ref{lem:vanish}(1) there is a linear extension of $P'$ with $k-2$ elements between $x$ and $y'$. In $P$ it has $y$ exactly $k$ places after $x$ and $u$ directly before $y$, a contradiction.

Suppose that (E$^*_k$) fails for some $v>y$, that is, $|P_{x<\cdot<v}\cup\{y\}|\le k$. We may assume that $v$ covers $y$. Merge $y$ and $v$ to $y'$. Again $P'_{<x}=P_{<x}$, as $y\not<x$. Now $P'_{>y'}=P_{>y}\setminus\{v\}$, and $P'_{x<\cdot<y'}=(P_{x<\cdot<v}\cup P_{x<\cdot<y})\setminus\{y\}$ has at most $k-1$ elements. As $N_{k+1}>0$,
$|P'_{<x}|+|P'_{>y'}|\le(n-2-k)-1\le|P'|-2-(k-1)$. By Lemma~\ref{lem:vanish}(1) there is a linear extension of $P$ with $y$ exactly $k$ places after $x$ and $v$ directly after $y$, a contradiction. Suppose finally that $|P_{>x}\cup\{y\}|\le k$. If there is some $v>y$, then $P_{x<\cdot<v}\cup\{y\}\subseteq P_{>x}\cup\{y\}$, and we are in the case before.
If not, let $P'$ be $P$ with $y$ made greater than all other elements. This is a poset, as $y$ is maximal. It has at most $k-1$ elements between $x$ and $y$, and $|P'_{<x}|=|P_{<x}|\le n-2-k$. So there is a linear extension with $y$ last and exactly $k$ places after $x$, a contradiction.
\end{proof}

\begin{example}\label{ex:last}
Let $P$ consist of $x<y$ and two chains $w_1<w_2<y$ and $x<u_1<u_2$, with only the relations implied by these. Then $(N_1,\dots,N_5)=(1,2,4,6,6)$. For $k=2$ we are in the doubling case. Here $(H(0),H(1),H(2))=(1,1,2)$, so $H$ is not log-concave across $t=1$, and the two sides need separate arguments. If we remove $x$, the numbers $c_0,c_1,c_2$ are $0,0,1$, and if we remove $w_1$, they are $1,2,3$. So equality is not inherited here, and the bound on $|Q_{<y}\setminus\{x\}|$ in Lemma~\ref{lem:inherit}(3) cannot be omitted. If $w_2<u_1$ is added, (C$_2$) fails for this pair and $(N_1,\dots,N_5)=(1,2,3,2,1)$.
\end{example}

\section*{Provenance and use of AI}
This paper is entirely AI-generated. It is a by-product of formalizing another paper in Lean. Claude (Anthropic)
found and checked the proofs, wrote the Lean formalization, searched the literature, and wrote the text.
OpenAI Codex reviewed the paper and suggested the present proofs of Lemma~\ref{lem:bochner} and of condition (E$_k$) in Section~\ref{sec:eq}.
The author claims no personal credit for the results or the proofs, and takes responsibility for the content.
No part of the paper has yet been fully checked and understood by a human.


\begin{thebibliography}{99}
\raggedright\setlength{\itemsep}{3pt}
\bibitem{Ag} A.~Aguilera, \emph{A gap above one third in the balance constants of finite posets}, preprint (2026).
\arxiv{2612.27594}.
\bibitem{Ag2} A.~Aguilera, \emph{Insertion slots and couplings for linear extensions}, preprint (2026).
\href{https://hexagonmath.org/2612.08966v1}{Hexagon:2612.08966v1}.
\bibitem{ABCH} M.~Aires, M.~Bai, S.~H.~Chan and S.~Heilman, \emph{A formal verification of the $1/3$--$2/3$ conjecture and the
Brightwell--Sah conjecture}, preprint (2026). \href{https://hexagonmath.org/2612.03278v1}{Hexagon:2612.03278v1}.
\bibitem{CP} S.~H.~Chan and I.~Pak, \emph{Log-concave poset inequalities}, J. Assoc. Math. Res. \textbf{2} (2024),
53--153. \arxiv{2110.10740}.
\bibitem{CPintro} S.~H.~Chan and I.~Pak, \emph{Introduction to the combinatorial atlas}, Expo. Math. \textbf{40}
(2022), 1014--1048. \arxiv{2203.01533}.
\bibitem{CPP} S.~H.~Chan, I.~Pak and G.~Panova, \emph{Extensions of the Kahn--Saks inequality for posets of width two},
Comb. Theory \textbf{3} (2023), no.~1, Paper~8. \arxiv{2106.07133}.
\bibitem{Gr} M.~Gracie, \emph{The $1/3$--$2/3$ conjecture for interval orders}, preprint (2027).
\href{https://hexagonmath.org/2701.01829v1}{Hexagon:2701.01829v1}.
\bibitem{vHYZ} R.~van Handel, A.~Yan and X.~Zeng, \emph{The extremals of the Kahn--Saks inequality}, Adv. Math.
\textbf{456} (2024), Paper~109892. \arxiv{2309.13434}.
\bibitem{Ho} B.~S.~Ho, \emph{An injection for Stanley's inequality}, preprint (2026).
\href{https://hexagonmath.org/2612.03961v1}{Hexagon:2612.03961v1}.
\bibitem{KS} J.~Kahn and M.~Saks, \emph{Balancing poset extensions}, Order \textbf{1} (1984), 113--126.
\doi{10.1007/BF00565647}.
\bibitem{PW} Q.~Peng and P.~Wu, \emph{A balance bound above $2/7$ for finite posets}, preprint, version 2.0.0 (2026).
\doi{10.5281/zenodo.25076337}.
\bibitem{SvH} Y.~Shenfeld and R.~van Handel, \emph{Mixed volumes and the Bochner method}, Proc. Amer. Math. Soc.
\textbf{147} (2019), 5385--5402. \arxiv{1811.08710}.
\bibitem{SvH2} Y.~Shenfeld and R.~van Handel, \emph{The extremals of the Alexandrov--Fenchel inequality for convex polytopes}, Acta Math.
\textbf{231} (2023), 89--204. \arxiv{2011.04059}.
\bibitem{St} R.~P.~Stanley, \emph{Two combinatorial applications of the Aleksandrov--Fenchel inequalities}, J. Combin.
Theory Ser.~A \textbf{31} (1981), 56--65. \doi{10.1016/0097-3165(81)90053-4}.
\bibitem{Vi} B.~Vignali, \emph{Counterexamples to two conjectures of Aires and Kahn on average heights in posets}, preprint
(2026). \href{https://hexagonmath.org/2612.03387v2}{Hexagon:2612.03387v2}.
\bibitem{V} J.~T.~Virtanen, \emph{An inclusion coupling of prefix laws and the Chan--Pak rank inequality for all finite
posets}, preprint (2026). \arxiv{2610.25227}.
\end{thebibliography}
\end{document}